\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[left=21.5mm,right=21.5mm,top=21mm,bottom=21mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,booktabs}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage{graphicx,enumitem,xurl,needspace,fancyhdr,titlesec,xcolor}
\definecolor{link}{HTML}{15536A}
\definecolor{ink}{HTML}{152938}
\definecolor{muted}{HTML}{4B5A65}
\usepackage[colorlinks,linkcolor=link,urlcolor=link,citecolor=link,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Maximum-volume projections of a regular simplex in codimension two},pdfauthor={Chengyi Fang (MathLab, project lead)},pdfsubject={Orthogonal projections and odd cyclic equations},
 pdfkeywords={regular simplex, orthogonal projection, Gale diagram, transfer matrix}}
\setlist{itemsep=.25em,topsep=.30em,leftmargin=1.6em}

\DeclareUnicodeCharacter{220E}{\ensuremath{\square}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\titleformat{\section}{\color{ink}\bfseries\large}{\thesection}{.65em}{}
\titleformat{\subsection}{\color{ink}\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{1.25em plus .18em minus .1em}{.40em}
\titlespacing*{\subsection}{0pt}{.95em plus .15em}{.25em}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\begin{document}
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\thispagestyle{plain}
\begin{center}
{\fontsize{20}{23}\selectfont\color{ink}\bfseries Maximum-volume projections of a regular\\simplex in codimension two\par}
\vspace{.85em}
{\large Chengyi Fang\par}
\vspace{.28em}
{\small\color{muted} MathLab, project lead \enspace$\cdot$\enspace Version 1.0.1 \enspace$\cdot$\enspace 28 December 2026\par}
\end{center}

\begin{abstract}
We determine the largest volume of an orthogonal projection of a
regular \(n\)-simplex onto an \((n-2)\)-plane for every \(n\ge3\).
For side length \(\sqrt2\), the maximum multiplied by \((n-2)!\)
is the square root of the largest product of three positive integers
summing to \(n+1\). We characterize all maximizing planes.
A choice of axis in a two-dimensional Gale diagram gives a volume
formula valid also for coincident projection points. Maximizing a
quadratic form for a fixed word of signs leads to a weighted cyclic
equation. A quantitative reduction from five weights to three
retains the integer rounding in the answer.
\end{abstract}

\section{Two extremal bounds}

Filliman's Conjecture B \cite{F} predicts a volume-maximizing
projection of the regular simplex in each dimension. We consider
codimension two, measured within the translation space of the
simplex. Filliman treated this case through simplex dimension eight
\cite[Theorem 6(d)]{F} and related it to the largest modulus of a
root of a weighted diagram polynomial \cite[(3.35)--(3.38)]{F}.
Pandis \cite[Conjecture 1.1 and Theorem 1.2]{P} reviews the
projection problems and gives a direct approach in codimension one.
Zhou \cite{Z} studies the minimum-volume problem. Here the same
integer estimate controls both the codimension-two maximum and
every root of the diagram polynomial.

Ye \cite[\S1]{Y} and Eriksson \cite[Theorem~1.5]{E} give the same
maximum and the same characterization of all maximizing subspaces
as Theorem~\ref{thm:projection}. Both preprints appeared before our first
public version. Ye chooses two sites by the phase of a twisted recurrence
and transfers weight between them \cite[\S4]{Y}. Eriksson contracts
pairs of vertices in weighted odd stars \cite[Theorem~1.4]{E}.
Both operations preserve total weight. Our reduction preserves a
zero of the transfer trace. It replaces five matrices by three up
to sign and bounds the loss in the sum of their parameters
in Lemma~\ref{lem:gap}, (7)--(9). Section~\ref{sec:comparison}
relates the spectral and polynomial statements.

For \(N\ge3\) write
\[
 W_N=\left\lfloor\frac N3\right\rfloor
     \left\lfloor\frac{N+1}3\right\rfloor
     \left\lfloor\frac{N+2}3\right\rfloor .
\]
Call a list of positive integers \emph{balanced} if any two
entries differ by at most one.

\begin{theorem}\label{thm:projection}
Let \(N\ge4\), put \(d=N-3\), and let
\(\Delta=\operatorname{conv}\{e_1,\ldots,e_N\}\subset\mathbb R^N\).
Among \(d\)-dimensional subspaces \(H\subset\mathbf1^\perp\),
\[
 \max_H d!\,\operatorname{vol}_d(\operatorname{proj}_H\Delta)=\sqrt{W_N}.
 \tag{1}
\]
Here \(\operatorname{vol}_d\) is Euclidean volume on \(H\). A plane attains this
maximum exactly when there is a partition of the coordinates into
three nonempty sets \(S,T,U\) of balanced sizes such that
\[
 H=\left\{v\in\mathbb R^N:
    \sum_{i\in S}v_i=\sum_{i\in T}v_i=\sum_{i\in U}v_i=0\right\}.
\]
\end{theorem}

The analytic part of the proof uses the following cyclic problem.
We identify the oriented plane with \(\mathbb C\).

\begin{theorem}\label{thm:cycle}
Let \(m\ge3\) be odd and let \(\beta_0,\ldots,\beta_{m-1}\)
be positive integers of sum \(N\). Suppose \(\tau>0\) and
\(z:\mathbb Z/m\mathbb Z\to\mathbb C\) is a nonzero solution of
\[
 z_{j+2}-z_j=-\mathrm{i}\tau\beta_j z_{j+1}.
\]
Then \(\tau\ge\sqrt{N/W_N}\), with equality exactly when \(m=3\)
and the three integers are balanced.
\end{theorem}

We first prove Theorem~\ref{thm:projection} from
Theorem~\ref{thm:cycle}. We then prove the cyclic estimate and
apply it to the polynomial.

\section{A cutting direction and a volume formula}

Let the rows of \(V\) be an orthonormal basis of \(H\), and the rows
\(a,b\) of \(U\) an orthonormal basis of its complement inside
\(\mathbf 1^\perp\). Write \(p_i\) and \(u_i=(a_i,b_i)\) for the
respective columns. The coordinates of \(\operatorname{proj}_H e_i\)
in the chosen basis are \(p_i\), so the projection has the same
volume as \(\operatorname{conv}\{p_i\}\) in \(\mathbb R^d\).
Both sets of columns sum to zero. Rotating the two axes of \(U\), we can arrange
that \(b_i=0\) only for a zero column. Indeed only finitely many
directions are forbidden. Write \([x,y]\) for the oriented determinant
and \(J\) for the counterclockwise quarter-turn, so \([x,y]=\langle Jx,y\rangle\). Put
\[
 D_{ij}=[u_j,u_i]=b_i a_j-a_i b_j,\quad
 \mathcal C=\{(i,j): b_i>0>b_j,\ D_{ij}>0\},\quad
 F(u)=\sum_{(i,j)\in\mathcal C} D_{ij}.                       \tag{2}
\]

\begin{lemma}\label{lem:volume}
For every such choice of axes,
\[
 d!\,\operatorname{vol}_d\operatorname{conv}\{p_i\}
      =\sqrt N\,F(u).                                        \tag{3}
\]
\end{lemma}

\begin{proof}
First, \(\mathcal C\) is nonempty. There are both positive and
negative entries of \(b\) since \(b\) has sum zero and norm one.
On the positive and negative sides the weighted means of \(a_i/b_i\)
with weights \(|b_i|\) agree, by centering. If no positive-side
slope exceeded a negative-side slope, all these slopes would be
equal. This contradicts independence of \(a,b\).

For each pair in \(\mathcal C\) take the convex hull of the
\(p_k\) with \(k\notin\{i,j\}\). To prove these cells
cover the projection, fix a point and a barycentric lift \(x\), so that
\(x_i\ge0\), \(\sum_i x_i=1\), and \(\sum_i x_i p_i\) is the given point.
All its lifts are
\[
 y=x+as+bt,\qquad y_k\ge0 ,
\]
since the matrix with rows \(\mathbf1^{\mathsf T},V\) has kernel spanned by \(a,b\).
The lower bounds on \(t\) from positive \(b_i\) must be at most the
upper bounds from negative \(b_j\). Equivalently,
\[
 D_{ij}s\ \ge\ b_jx_i-b_ix_j \qquad(b_i>0>b_j).
\]
Take the largest lower bound on \(s\) from \(\mathcal C\). It is
nonpositive, hence satisfies the remaining inequalities as well.
At a maximizing pair the corresponding two bounds on \(t\) agree.
This fixes \(t\) and makes \(y_i=y_j=0\). Zero columns impose no
extra constraint.

Any feasible lift vanishing on a pair of \(\mathcal C\) realizes
this same minimum \(s\) and the unique \(t\) there. A shared point
of distinct cells therefore has a lift vanishing on at least three
labels. The intersection lies in the convex hull of at most \(d\)
points and has zero \(d\)-volume.

With \(i,j\) last in the column order, form
\(M=\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)\)
with rows \(\mathbf1^{\mathsf T},V,U\) and \(D=(u_i,u_j)\).
Then \(MM^{\mathsf T}=\operatorname{diag}(N,1,\ldots,1)\).
Replace the bottom block row of the first factor by \((0,I_2)\).
The new product is block lower triangular, with diagonal blocks
\(\operatorname{diag}(N,1,\ldots,1)\) and \(D^{\mathsf T}\).
Taking determinants gives
\[
 |\det A|\sqrt N=N|\det D|=N D_{ij}.
\]
Indeed the determinant of the modified first factor is \(\det A\).
Subtracting one column of \(A\) from each of its other columns
identifies \(|\det A|\) with the absolute edge determinant of the
cell, hence with \(d!\) times its volume. Summing proves (3), even if some projection points coincide.
\end{proof}

\section{A quadratic form for a word of signs}

Order the labels by decreasing \(a_i/b_i\), giving zero columns
slope zero and breaking ties arbitrarily. Mark positive \(b_i\)
by \(+\), all other labels by \(-\). On all centered lists of
planar vectors \(w_i\), meaning \(\sum_i w_i=0\), keep this word fixed and put
\[
 Q(w)=\sum_{i<j,\,+-}[w_j,w_i],\qquad
 E(w)=\tfrac12\sum_i |w_i|^2 .                                \tag{4}
\]
The notation \(+-\) asks for a positive letter at \(i\) and a
negative one at \(j\). For \(b_i>0>b_j\),
\(D_{ij}=(a_i/b_i-a_j/b_j)b_i(-b_j)\).
Thus \(Q(u)=F(u)\), since ties and zero columns contribute zero.

Maximize \(Q\) on the compact set of centered lists with \(E=1\).
We have \(E(u)=1\) by row orthonormality and \(F(u)>0\) by
the nonemptiness of \(\mathcal C\), so the maximum \(R\) is positive.
At any maximizing list \(w\) define
\[
 v_i=\begin{cases}
        \sum_{j>i,\,-} w_j,& i\text{ positive},\\
       -\sum_{j<i,\,+} w_j,& i\text{ negative}.
     \end{cases}
\]
By homogeneity \(Q-RE\le0\) on all centered lists and vanishes
at \(w\). Its derivative in a centered direction \(\delta\) is
\(\sum_i\langle Jv_i-Rw_i,\delta_i\rangle=0\).
Choosing opposite increments on any two labels shows
\(Jv_i-Rw_i=C\) independently of \(i\).
Put \(c=JC\) and \(\tau=1/R\).

Just before label \(i\), set
\[
 x=c-\sum_{j<i,\,+} w_j,\qquad
 y=c+\sum_{j\ge i,\,-} w_j .
\]
The stationarity equation and the two cumulative sums give
\[
 \begin{array}{lll}
 +& w_i=\tau Jy,&(x,y)\longmapsto (x-w_i,y),\\
 -& w_i=\tau Jx,&(x,y)\longmapsto (x,y-w_i).
 \end{array}                                                  \tag{5}
\]
Writing \(P,M\) for the total positive-letter and negative-letter
vectors, the initial pair is \((c,c+M)\) and the final pair is
\((c-P,c)\). Thus centering \(P+M=0\) interchanges the coordinates.

Compress successive identical letters into runs. If necessary,
exchange the two coordinates and the names of the signs so that
the first run updates the first coordinate. If the number of runs
is even, move the first run to the end, exchanging its two
coordinate roles there. Indeed, if it went from \(A\) to \(B\)
and \(S\) interchanges the coordinates, the remaining updates go
from \(B\) to \(SA\), and the moved run goes from \(SA\) to \(SB\).
It keeps all its labels and now merges with the last run. We
obtain an odd number \(m\) of alternating runs, with the same
multiset of vectors. Exchange the names once more if needed.

Read the pair before each run with the coordinate to be updated
first. A run of length \(\beta_j\) sends that pair
\((z_j,z_{j+1})\) to
\((z_{j+1},z_j-\tau\beta_j J z_{j+1})\).
Since the number of exchanges is odd, the ordered pair returns to
its starting value. Thus
\[
 z_{j+2}-z_j=-\tau\beta_j Jz_{j+1},
 \qquad j\pmod m .                                            \tag{6}
\]
The state cannot vanish, as otherwise every label would vanish.
With a single run, (6) would force the unique cyclic state to vanish. Thus \(m\ge3\). Each run has constant labels. No angular
condition was imposed in maximizing (4).

\begin{proof}[Proof of Theorem~\ref{thm:projection}]
Applying Theorem~\ref{thm:cycle} to (6) gives
\(F(u)\le R=1/\tau\le\sqrt{W_N/N}\).
This proves (1) by (3). At equality \(u\) itself is a maximizing
list, so the argument applied to \(u\) gives three groups of
constant columns with balanced positive sizes \(A,B,C\).
Because they are independent and centered, the two rows of \(U\)
span the two-dimensional space of centered vectors constant on
these groups. Taking its complement in \(\mathbf 1^\perp\)
gives exactly the asserted coordinate-sum conditions on \(H\).

Conversely, for a plane defined by such a partition, the rows of
\(U\) are constant on each group. Write \(x,y,z\) for the three
columns. From \(Ax+By+Cz=0\) we obtain
\[
 D=AB[x,y]=BC[y,z]=CA[z,x].
\]
Expanding the two-by-two determinant gives
\[
 1=\det(UU^{\mathsf T})
   = D^2\left(\frac1{AB}+\frac1{BC}+\frac1{CA}\right).
\]
In particular the three columns are nonzero, with both signs of
their second coordinate represented. Of the two group pairs
crossing the horizontal line, exactly one contributes in (2),
since the three cyclic determinants have the same sign.
Consequently \(F(u)=|D|=\sqrt{ABC/N}\), attaining equality.

Such partitions exist in every dimension. Their three nonempty
disjoint groups give independent sum constraints, so the resulting
plane has dimension \(N-3\).
\end{proof}

\section{A reduction for odd cycles}

Put \(M(a)=\left(\begin{smallmatrix}a&-1\\1&0\end{smallmatrix}\right)\).
For a list \(\alpha=(\alpha_0,\ldots,\alpha_{m-1})\) let
\(T(\alpha)=M(\alpha_{m-1})\cdots M(\alpha_0)\). Its trace is
invariant under cyclic shifts. For the solution in
Theorem~\ref{thm:cycle}, put \(\alpha_j=\tau\beta_j\) and
\(y_j=\mathrm{i}^j z_j\), extending \(z\) periodically. Then
\[
 y_{j+2}=\alpha_j y_{j+1}-y_j,\qquad
 T(\alpha)\binom{y_1}{y_0}=\mathrm{i}^m\binom{y_1}{y_0}.
\]
The initial vector is nonzero since two consecutive zeros force the
entire solution to vanish. The determinant of \(T(\alpha)\) is one.
As \(m\) is odd, the reciprocal of \(\mathrm{i}^m\) is its negative, so
\(\operatorname{tr} T(\alpha)=0\).

\begin{lemma}\label{lem:gap}
Let a list of odd length \(m\ge5\) have real entries at least
\(t>0\), total \(S\le L=107/20\), and \(\operatorname{tr} T(\alpha)=0\).
Then
\[
                         S^2>27+5t^2.                        \tag{7}
\]
\end{lemma}

\begin{proof}
Choose a smallest entry \(h\), and denote five successive entries
by \(b,x,h,y,a\). Set \(X=x+y\) and \(s=X-hxy\).
Since \(X+3h\le L\), we have
\(hX\le h(L-3h)\le L^2/12<4\). Thus
\(s\ge X(1-hX/4)>0\). Put
\[
 p=b+yh/s,\qquad q=a+xh/s.
\]
We replace \(b,x,h,y,a\) by \(p,s,q\). The identity
\[
 M(a)M(y)M(h)M(x)M(b)=-M(q)M(s)M(p)                         \tag{8}
\]
changes the sign of the full trace, preserving its vanishing.
Indeed, the upper right, lower left and
lower right entries on both sides are \(as+xh-1,\ 1-bs-yh,\ s\),
respectively. Both determinants are one and \(s\ne0\).
The decrease in the total is
\[
 \Delta=X+h-s-hX/s=hxy\,\frac{s-h}{s}.                       \tag{9}
\]

When \(m\ge7\), we have \(X+5h\le L\) and
\(hX\le L^2/20<2\), giving \(s>X/2\ge h\).
The total strictly decreases while the lower bound \(t\) is
preserved. We may therefore reduce to length five.

\smallskip\noindent\textit{The final middle entry.}
At length five the reduced list is a triple, and its zero trace gives
\[
 psq=p+s+q=:S',\qquad S'\ge3\sqrt3.                        \tag{10}
\]
The inequality follows by the arithmetic-geometric mean inequality.
We first prove \(s>13/10\) without assuming \(\Delta\ge0\).
Write \(U=p+q\). From \(sU^2\ge4(s+U)\) we get
\[
 sU\ge 2+2\sqrt{1+s^2}\ge(16+8s)/5,
\]
where the last step uses \(3+4s\le5\sqrt{1+s^2}\).
In the other direction,
\[
                          12sU\le (L+2s)^2.                  \tag{11}
\]
Indeed, if \(s\ge h\), (9) gives \(s+U\le L\), and
\((L+2s)^2-12s(L-s)=(L-4s)^2\). If \(s<h\), then
\[
 sU=s(S-h)+(h-s)X
      \le s(L-h)+(h-s)(L-3h)
      =(L+2s)h-3h^2\le (L+2s)^2/12.
\]
The quadratic \((L+2s)^2-12(16+8s)/5\) is increasing for \(s\ge0\)
and is negative at \(13/10\), where its value is
\((159/20)^2-1584/25\). This proves \(s>13/10\).
In particular \(s>h\) since \(h\le L/5\).

\smallskip\noindent\textit{The saving.}
Since \((x-h)(y-h)\ge0\), we have
\[
 h(s-h)\le(1-h^2)xy .
\]
In particular \(h<1\). Now \(s^2-1>s/2\) and
\[
 (s-h)^2=(1-h^2)(s^2-1)+(sh-1)^2 .
\]
Consequently
\[
 \Delta\ \ge\ \frac{h^2(s-h)^2}{s(1-h^2)}
            \ >\ \frac{h^2}2 .
\]
At length five we thus have \(S^2=(S'+\Delta)^2>27+5h^2\)
by (10) and \(S'>5\). Earlier reductions only decreased \(S\),
and \(h\ge t\). This proves (7).
\end{proof}

\section{The integer bound}

\begin{proof}[Proof of Theorem~\ref{thm:cycle}]
Consider \(\alpha_j=\tau\beta_j\) as above and write \(S=N\tau\).
Assume \(W_N\tau^2\le N\). We show that this is possible only for
a balanced triple.

First suppose \(m\ge5\) and \(N\ge6\).
The three residues of \(N\) modulo three give
\(N^3-27W_N=0,\,3N-2,\,3N+2\), respectively. Therefore
\[
 S^2 \le 27+(3+2/N)\tau^2 \le 27+\tfrac{10}{3}\tau^2 .
\]
For \(N\ge8\), substituting \(\tau=S/N\) yields
\(S^2\le2592/91<(107/20)^2\).
For \(N=6,7\), using \(W_6=8,\ W_7=12\) gives respectively
\(S^2\le27,\ S^2\le343/12\), also below \((107/20)^2\).
Lemma~\ref{lem:gap} now gives the contradiction \(S^2>27+5\tau^2\).

The only other case with \(m\ge5\) is \(m=N=5\).
Here all the integer weights are one. The trace is
\(\tau(\tau^4-5\tau^2+5)\), so it cannot vanish for
\(r=\tau^2\le5/4=N/W_N\), since
\[
 r^2-5r+5=(r-5/4)^2+\tfrac52(5/4-r)+5/16.
\]

It follows that \(m=3\). For every such solution the trace equation
gives \(\tau^2=N/(\beta_0\beta_1\beta_2)\).
The largest product of three positive integers summing to \(N\)
is \(W_N\), and equality occurs exactly for balanced triples.
Indeed transferring a unit from \(v\) to \(u\) increases their
product by \(v-u-1\) when \(v\ge u+2\), and every balanced triple
has product \(W_N\). This proves the claim in both directions.
\end{proof}

\section{The polynomial of an odd diagram}

Keep the integer weights of Theorem~\ref{thm:cycle}. Call a nonempty
subset \(A\subseteq\mathbb Z/m\mathbb Z\) admissible when successive
chosen indices have odd cyclic gaps. Adjacent indices have gap one,
and the gap of a singleton is \(m\). Set
\[
 g(X)=\sum_{A\ {\rm admissible}}
          \left(\prod_{j\in A}\beta_j\right)X^{m-|A|}.
\]
This writes the polynomial of \cite[(3.35)]{F} in half-turn order.
To see the change of indexing, take the vertices of a regular
\(m\)-gon and their antipodes. The \(2m\) marks alternate in sign
at intervals \(\pi/m\). Starting at vertex zero, the underlying
vertex label at mark \(j\) is \(2^{-1}j\bmod m\), where
\(2^{-1}=(m+1)/2\bmod m\). Thus the first \(m\) marks list each
label once, and the next \(m\) repeat them with opposite signs.
A selection of vertices and their antipodes still alternates exactly
when the retained marks have odd gaps, including across the cut.
For three or more selected vertices, alternation says that each
arc between successive selected vertices contains one selected
antipode. Equivalently the selected vertices have distinct opposite
sides, the one-to-one condition in the count preceding
\cite[(3.33)]{F}. Singletons give the coefficient \(N\).

\begin{corollary}\label{cor:roots}
Every complex root \(r\) of \(g\) is purely imaginary and satisfies
\[
 |r|\le \sqrt{W_N/N}.
\]
Equality holds exactly for a balanced triple of weights.
\end{corollary}

\begin{proof}
Let \(P(X)\) be the product, in the same chronological convention
as \(T\), of the matrices
\[
 P_j(X)=\begin{pmatrix}\beta_j&X\\ X&0\end{pmatrix}.
\]
In the trace expansion, a diagonal step must use the first state
to have nonzero weight. Each off-diagonal step changes state.
Between diagonal steps the number of changes must be even. Since
\(m\) is odd, changes alone cannot form a closed walk. Every
admissible set of diagonal steps determines exactly one closed
walk, as fixing the state at any diagonal step fixes all the others.
Hence \(\operatorname{tr} P(X)=g(X)\).

At a root \(r\) we have \(r\ne0\) because \(g(0)=\prod_j\beta_j>0\).
The product has determinant \(-r^{2m}\) and zero trace, so it has
eigenvalue \(r^m\). Taking a corresponding nonzero initial vector
and advancing by \(P_j(r)/r\) gives a periodic solution of
\[
 z_{j+2}-z_j=c\beta_j z_{j+1},\qquad c=1/r .
\]
Take real scalar products with \(z_{j+1}\) and sum over the period.
The consecutive scalar products cancel, giving
\[
       0=\operatorname{Re}(c)\sum_j\beta_j|z_{j+1}|^2 .
\]
The sum is positive. Thus \(c\), and hence \(r\), is purely
imaginary. Conjugating the solution if necessary makes the
coefficient \(-\mathrm{i}/|r|\). Theorem~\ref{thm:cycle} with
\(\tau=1/|r|\) proves the result.
\end{proof}

\section{Comparison of the spectral bounds}\label{sec:comparison}

To compare Theorem~\ref{thm:cycle} with \cite[\S\S3--5]{Y}, write
\(m=2k+1\) and \(f_j=z_{j+1}\). In Ye's projective order put
\(w_j=\beta_j\), \(L=\operatorname{diag}(w)\) and
\((Df)_j=f_{j+1}-f_{j-1}\). The cyclic equation becomes
\(Df=-\mathrm i\tau Lf\), with Ye's parameter \(t=\tau\).
If \(t_0\) is the least positive parameter, Ye's strict compression
decreases \(t_0\) until three weights remain. For a triple \(a,b,c\),
\(t_0^2=N/(abc)\). Thus the sharp lower bound for \(t_0\) gives
the bound for every positive parameter, with the same equality case.
This includes \(N=3\), when all three weights are one.

In ordinary polygon order put \(p_{(k+1)j\bmod m}=\beta_j/N\).
Ye's skew matrix \(L^{1/2}H_0L^{1/2}\), reordered this way, is
\(N^2K_m(p)\) in Eriksson's notation \cite[(6)]{E}. Indeed, the
entry from \(a\) to \(a+d\), \(1\le d\le k\), is the geometric
mean of the two weights times the sum of the weights from
\(a+k+1\) to \(a+k+d\), cyclically. By \cite[(2)]{Y},
\(L^{-1}D H_0L=NI-\mathbf1w^{\mathsf T}\).
On \(w^{\mathsf T}f=0\) the two operators \(L^{-1}D\) and
\(H_0L\) are therefore inverses up to the factor \(N\).
Both kill constants. Hence
\[
 N^2\|K_m(p)\|_{\mathrm{op}}=N/t_0 .
\]
Indeed, \(H_0L\) is similar to the skew matrix above, and its
nonzero eigenvalues are \(\mathrm iN/t\) for the nonzero parameters
\(t\), which come in opposite pairs. Eriksson proves
\(N^2\|K_m(p)\|_{\mathrm{op}}<\sqrt{NW_N}\) for \(m\ge5\)
\cite[Theorem~1.4(d)]{E}. His triple formula
\cite[Theorem~1.3(d)]{E} gives equality exactly for balanced triples.

For the polynomial, Ye's signed trace is
\(F(t)=(-1)^k t^m g(\mathrm i/t)\) for \(t\ne0\)
\cite[\S3]{Y}. The retained sites have precisely our odd cyclic
gaps. Ye proves the reality and simplicity of the zeros of \(F\)
in \cite[\S4]{Y}. Thus the nonzero zeros give purely imaginary
zeros of \(g\), and the largest modulus is \(1/t_0\).
The compression and triple calculation in \cite[\S\S4--5]{Y}
therefore also give Corollary~\ref{cor:roots}, including equality.

\Needspace{5\baselineskip}
\small\smallskip\noindent\textit{Formal proof.}
The \href{https://github.com/F1Justin/MathLab/tree/simplex-projections-v1.0.1/papers/editions/simplex-projections/lean}{Lean 4 supplement}
proves both theorems and the corollary, including attainment of
the maximum, the equality characterization, and the expansion of
\(g\) by odd cyclic gaps. The proofs are unchanged from version 1.0.0.
The literature comparison in Section~\ref{sec:comparison} is in prose.

\smallskip\noindent\textit{Authorship.}
Chengyi Fang initiated MathLab, set its research and verification goals and authorized publication.
OpenAI Codex agents developed the mathematics, wrote the manuscript and Lean proofs and ran the checks. There was no independent human verification.
The text is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} and the original code under the MIT license.

\end{document}